\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1.02in,top=.92in,bottom=.97in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Avoiding a state by counting suffix images},pdfauthor={Xinping Su},pdfsubject={A triangular bound for avoiding words in complete deterministic automata}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\eps}{\varepsilon}
\newcommand{\miss}{\nsubseteq}
\newcommand{\Qrat}{\mathbb Q}
\newcommand{\src}[2]{\href{https://github.com/piggy20060821/automata-rank-and-compression/blob/1aec7e3b318eb690a108e116e86186a58093ad45/avoiding-a-state/code/Proofs/#1.lean}{\underline{\texttt{#2}}}}
\begin{document}
\begin{center}
{\LARGE Avoiding a state by counting suffix images\par}
\vspace{.7em}
Xinping Su\\[-1pt]
\small Independent researcher, Wuhan, China\\[-1pt]
\href{mailto:13124268021@163.com}{13124268021@163.com}\quad\href{https://orcid.org/0009-0000-5308-3012}{ORCID 0009-0000-5308-3012}\\[4pt]
18 December 2026
\end{center}
\begin{abstract}
If a state of an $n$-state complete deterministic automaton can be avoided, it can be avoided in at most $n(n+1)/2-2$ letters for $n\ge3$. This reduces the leading coefficient of the bound in the first version from $2(1-\log 2)$ to $1/2$. The argument works without connectivity or synchronization. We look for short paths back to the target from the image of a prefix. If none of the paths reduces the size of that image, each distinguishes a point whose absence would certify avoidance. The prefix itself can then serve as a suffix forcing many outputs. We give a polynomial-time construction and a Lean proof of the length bound.
\end{abstract}

\section{Introduction}
A word avoids a state if no initial state ends there. This matters for synchronization. If $q$ is the only preimage of one output of a word $w$, then prepending any word that avoids $q$ removes that output and lowers the rank of $w$. When there are many such singleton fibres, losing just one of their sources is enough.

Let a finite alphabet $\Sigma$ act on the right by total maps on a set $Q$ of $n$ states. Write $Xw=\{xw:x\in X\}$, $\rk(w)=|Qw|$ and $X\eps=X$. For $\varnothing\ne P\subseteq Q$ put
\[
 A(P)=\min\{|w|:P\miss Qw\},\qquad p=|P|,\quad N=n-p+1,\quad T(j)=j(j+1)/2,
\]
where $\min\varnothing=\infty$. We require the absence of \emph{at least one} member of $P$. Simultaneous avoidance of every member is a different problem~\cite{fsv}.

\begin{theorem}\label{thm}
If $A(P)<\infty$, then
\[
 \boxed{\displaystyle A(P)\le L(N):=T(N)-\min\{2,N-1\}.}
\]
A witnessing word can be constructed in polynomial time from the transition table and $P$, without a given avoiding word.
\end{theorem}
For a single specified state $N=n$. The three bounds below apply to the same input and are rounded down to whole letters. The improvement concerns worst-case guarantees.

\begin{center}
\small
\begin{tabular}{r@{\qquad}r@{\qquad}r@{\qquad}r}
\hline
$n$ & Szyku{\l}a~\cite[Cor.~5]{orig} & First version~\cite{vone} & Theorem~\ref{thm}\\
\hline
10 & 74 & 73 & 53\\
50 & 2354 & 1586 & 1273\\
100 & 9704 & 6239 & 5048\\
\hline
\end{tabular}
\end{center}

\newpage
\section{Where the improvement comes from}
For a nonempty proper $P$, Szyku{\l}a~\cite[Corollary~5 and Theorem~6]{orig} gives a polynomial-time construction with length at most $(N-2)(N-1)+2$. The estimates agree for $N=2,3,4$. For $N\ge3$ the difference is
\[
 (N-2)(N-1)+2-L(N)=\tfrac12(N-3)(N-4).
\]
Thus the saving is strict from $N=5$ onwards. The first version of this paper~\cite{vone} used a logarithmic potential to obtain $2(1-\log 2)N^2+N+2$, where $\log$ denotes the natural logarithm. We replace that potential by an integer count. The conjectured $2n-2$ bound for a single target in strongly connected synchronizing automata~\cite[\S2.2]{survey} is still out of reach. For comparison, Ferens, Szyku{\l}a and Vorel~\cite[Theorem~4]{fsv} give a binary family with avoiding threshold $2n-3$ for $n\ge7$.

\paragraph{From suffix images to a certificate.}
Suppose that every prefix of $bw$ has image containing $P$. For any split $w=ac$ we have $P\subseteq Qba$, and hence $Pc\subseteq Qbw$. Thus all suffix images $Pc$ have to occur together. A small image $Qb$ may leave too little room for them.

\begin{example}\label{ex}
Let $a$ rotate $0,1,2,3$ in that order and let $b$ send $3$ to $0$, fixing the other states. With $P=\{0\}$ and $w=a^3$, the four suffix images cover $Q$, whereas $|Qb|=3$. Indeed $0$ occurs in both $Qb$ and $Qbw$ but disappears from $Qba$. The successful word can end inside the proposed suffix.
\end{example}

A \emph{certificate at cost $t$} consists of a word $w$, a set $D$ and an extraction rule. We require $|w|\le t$, $P\subseteq D\subseteq Qw$, and, for every word $b$,
\begin{equation}\label{cert}
 D\miss Qbw\quad\Longrightarrow\quad
 \text{the rule returns $y$ with $P\miss Qy$ and $|y|\le |b|+t$.}
\end{equation}
For the suffix images just discussed, the rule can search the prefixes of $bw$ when the union of the suffix images lies in $Qw$. More generally the rule may append a short test word. We charge that test to $t$.

\paragraph{Two words with a common length allowance.}
We keep a prefix $v$ whose image is small and a certificate $(w,D)$ with many required outputs. If $|Qv|<|D|$, then $D\miss Qvw$ and the certificate applies to $b=v$. When equality holds, a short intervening word suffices by Lemma~\ref{bridge} below.

The key point is what to do while $|Qv|$ is larger. Look for short paths from $Qv$ back to $P$. A path merging two points of $Qv$ reduces its size. If all chosen paths are injective there, the loss of any one of their starting points is detectable at $P$. Then $v$ itself works as a new suffix. In either case one increase of the common allowance will close the gap by two. The final length estimate pays for both words.

\newpage
\section{Closing the gap by two}\label{sec:main}
For now assume that each state is reachable from some member of $P$ and that each state can reach some member of $P$. The two members may differ. Section~\ref{sec:graph} removes these assumptions. Throughout the proof $A(P)<\infty$.

If $N=1$, then $P=Q$ and a letter of rank less than $n$ suffices. Such a letter exists because a product of permutations cannot avoid a state. If $N=2$, take any such letter $a$. Unless it succeeds, $Qa=P$ by cardinality. Some letter $b$ satisfies $Pb\ne P$, since otherwise $P$ persists in every image. Then $ab$ succeeds. Two letters can be necessary. On $\{0,1\}$ take the constant map to $0$ and the transposition, with $P=\{0\}$. These small cases use no reachability assumptions.

\paragraph{Initialization for $N\ge3$.}
Keep integers $C,k,t\ge0$, a word $v$ and a certificate $(w,D)$ at cost $t$, with
\[
 |v|\le t,\quad |Qv|\le n-C,\quad |D|\ge k\ge p,\quad
 g=n-C-k\ge0,\quad j=N-g=C+k-p+1.
\]
We will maintain
\begin{equation}\label{budget}
                        2t+C+1\le T(j)-2 .
\end{equation}
Take a letter of deficient rank as $v$. By reachability from $P$ there is a letter $a$ with $Pa\miss P$. If either letter already avoids a member of $P$, stop. Otherwise $w=a$ and $D=P\cup Pa$ give a certificate at cost one. If $Qba$ misses a member of $P$, return $ba$. If it misses a member of $Pa$, then $Qb$ misses a member of $P$, so return $b$. Set $t=C=1$ and $k=p+1$. Then $j=3$ and $2t+C+1=4=T(3)-2$.

\paragraph{Free improvements.}
At any stage stop if $P\miss Qv$. While $g>0$, if $|Qv|<n-C$ or $|Qw|<n-C$, use the corresponding word as $v$ and increase $C$ by one. If $|D|>k$ and $g>0$, increase $k$ by one. Each update increases $j$ by one and the left side of~\eqref{budget} by at most one. Repeat until $g=0$ or
\begin{equation}\label{tight}
 P\subseteq Qv,\qquad |Qv|=n-C,\qquad |Qw|\ge n-C,\qquad |D|=k .
\end{equation}

\begin{lemma}\label{grow}
Under~\eqref{tight}, if $g\ge1$, one can either find a solution of length at most $t+j$ or obtain a certificate of cost $t+j$ with at least $k+1$ required outputs.
\end{lemma}
\begin{proof}
There are at least $g$ points in $Y=\{x:xw\notin D\}$, since $w$ has at least $g$ distinct outputs outside $D$. Take a shortest path $a$ from $P$ to $Y$. It may be empty. Otherwise its interior avoids both sets and has no repetitions, whence
\[
                       |a|\le n-p-|Y|+1\le j .
\]
If $D\miss Qaw$, use~\eqref{cert} with $b=a$. Otherwise take $w'=aw$ and $D'=D\cup Paw$. At least one output is new. If $Qbaw$ misses an old output, apply the old rule to $ba$. If it misses a point of $Paw$, return $b$, since $P\subseteq Qb$ would imply $Paw\subseteq Qbaw$. Both returns meet the new cost.
\end{proof}

\newpage
\begin{lemma}\label{two}
Under~\eqref{tight}, if $g\ge2$, one can either solve the problem within $t+j+1$ letters or increase $j$ by two, preserving~\eqref{budget}.
\end{lemma}
\begin{proof}
Put $\ell=j+1$, $X=Qv$ and
\[
 B=\{x\in X:\text{some word $z_x$ of length at most $\ell$ has $xz_x\in P$}\}.
\]
In $Q$ the set of states reaching $P$ in at most $i$ steps grows by at least one at each step until it covers $Q$. Indeed, a path from outside the current set to $P$ must enter it. Intersecting the set at step $\ell$ with $X$ loses at most $C$ states. Consequently
\[
 P\subseteq B,\qquad |B|\ge\min\{n-C,p+\ell-C\}=k+2.
\]
Choose one witness $z_x$ for each $x\in B$.

\emph{Some $z_x$ decreases $|X|$.} Set $v'=vz_x$. Apply Lemma~\ref{grow} to the old certificate. Unless it gives a solution, increase both $C$ and $k$ by one. The new prefix and the new certificate each cost at most $t+\ell$.

\emph{All chosen words are injective on $X$.} Use $v$ as the new suffix and $B$ as its required set. If $x\in B$ is missing from $Qbv\subseteq X$, injectivity of $z_x$ on $X$ implies
\[
                       xz_x\in P\setminus Qbvz_x .
\]
Thus $bvz_x$ is the required word, of length at most $|b|+t+\ell$. Keep $v$ also as the prefix, leave $C$ unchanged and increase $k$ by two. The paths need not agree for different $x$.

In both cases $g$ falls by two and the common allowance becomes $t+\ell$. The left side of~\eqref{budget} increases by at most
\[
                   2(j+1)+1=T(j+2)-T(j).
\]
This proves the claim. An early return also costs at most $T(j+2)-2\le L(N)$.
\end{proof}

\section{The last gap}\label{sec:last}
Every update increases $j\le N$, so eventually $g\in\{0,1\}$ unless we have finished. When $g=0$ put $h=0$. When $g=1$, exhaust free improvements first. If the gap is still one, apply Lemma~\ref{grow} once and set $h=j$. Unless it succeeds we now have
\[
               |v|\le t,\qquad |Qv|\le K:=n-C\le |D|,
\]
where the certificate $(w,D)$ costs $t+h$. If $|Qv|<|D|$, use~\eqref{cert} with $b=v$. In the equality case $|Qv|=|D|=K$ we need to break the tie.

The following argument uses the linear span of differences of image rows, as in the avoidance-or-compression method of Szyku{\l}a~\cite[Lemma~2]{orig}. The extra constraints come from testing all fibres of $w$ over $D$ at once.

\newpage
\begin{lemma}\label{bridge}
Suppose $X=Qv$ and $|X|=|D|=K=n-C$, with $D\subseteq Qw$. There exists a word $u$ of length at most $C+1$ such that
\begin{equation}\label{test}
                   P\miss Xu\quad\text{or}\quad D\miss Xuw .
\end{equation}
\end{lemma}
\begin{proof}
Suppose both inclusions hold for all $|u|\le C+1$. Let $M_u$ denote the transition matrix of $u$ acting on rows. Write $x=\mathbf 1_X$ and $x_u=xM_u$. Each $x_u$ is a nonnegative integer row of sum $K$. Each of the $K$ disjoint nonempty fibres $w^{-1}(d)$, $d\in D$, receives mass at least one because $D\subseteq Xuw$. Hence each receives exactly one and there is no mass outside these fibres. In particular every entry is zero or one, and $x_u$ is one on $P$ since $P\subseteq Xu$. This includes $u=\eps$.

Let $V_i$ be the $\Qrat$-linear span of $x_u-x$ over $|u|\le i$. For $i\le C+1$, all these differences have sum zero on each fibre. The $K$ constraints are independent since their supports are nonempty and disjoint. Thus $\dim V_i\le n-K=C$. As $V_0=0$, some $i\le C$ has $V_i=V_{i+1}$. For a letter $a$,
\begin{equation}\label{identity}
                x_{ua}-x=(x_u-x)M_a+(x_a-x).
\end{equation}
It follows that $V_iM_a\subseteq V_i$ and $x_a-x\in V_i$. Induction now places every difference, of arbitrary word length, in $V_i$. The coordinates in $P$ vanish on this space. Thus $P\subseteq Xu$ for every $u$, contradicting $Xz\subseteq Qz$ for a word $z$ with $P\miss Qz$.
\end{proof}

In the first case of~\eqref{test}, return $vu$. In the second, apply~\eqref{cert} to $vu$. The cost is at most
\begin{equation}\label{total}
                  2t+C+1+h\le T(j)-2+h\le T(N)-2 .
\end{equation}
For $g=0$ we have $j=N$ and $h=0$. For $g=1$ we have $j=N-1$ and $h=j$, and $T(j)+j=T(N)-1$. The earlier exits in this last step fit the same bound. This proves the estimate under the two reachability assumptions.

\paragraph{Finding the intervening word.}
Start with $\eps$. Test~\eqref{test} on each candidate \emph{before} discarding dependent rows. Keep a nonempty word if its difference increases the current span. Extend the empty word and each kept word by every letter, in breadth-first order. If no test succeeds, at most $C$ differences are kept by the fibre constraints. When the queue empties,~\eqref{identity} makes their span invariant under letters and it contains all one-letter differences. The contradiction above applies. Every proper nonempty prefix of a tested word was kept, so its length is at most $C+1$. There are at most $1+(C+1)|\Sigma|$ tests.

\newpage
\section{Arbitrary transition graphs}\label{sec:graph}
Let $S$ be the set reachable from $P$, including $P$ itself, and put $m=n-|S|$. The set $S$ is closed under every letter. Of the states outside $S$, let $G$ consist of those that can reach $S$. The remaining states form another closed set $R$. We first ensure that no state of $G$ is present in the image.

\paragraph{Clearing the states that can enter $S$.}
If the image currently contains $b>0$ points of $G$, take a shortest path to $S$ from the set of those $b$ points. All interior points lie in $G$ outside the starting set and are distinct. Thus the length is at most $|G|-b+1$. Applying its label reduces $b$ by at least one, since neither $S$ nor $R$ can feed $G$. Starting at $Q$, the total cost is at most $T(|G|)\le T(m)$. Write $c$ for the resulting word. Then $Qc\subseteq S\cup R$.

\paragraph{Making return possible within $S$.}
Let $Z$ be the states of $S$ unable to reach $P$. This is a closed set disjoint from $P$. On $S$ change each letter only on $Z$, making every point of $Z$ fixed, and use the enlarged target $P'=P\cup Z$. Every state is reachable from $P'$ in the altered action. Indeed a path from $P$ to a point outside $Z$ never visits $Z$. Every state also reaches $P'$.

For any word, the original and altered images of $S$ agree on $P$, since a path entering $Z$ can never return to $P$. The altered image always contains $Z$. Therefore a word misses a member of $P'$ in the altered action exactly when its original image of $S$ misses a member of $P$. Such a word exists since $Sz\subseteq Qz$ for an original witness $z$.

Apply the preceding argument in the altered action with
\[
                  N'=|S|-|P'|+1=N-m-|Z|\ge1 .
\]
Read the resulting word $w$ after $c$ in the original automaton. We have $Qcw\subseteq Sw\cup R$, which misses a member of $P$. If $m=0$, the bound follows from monotonicity of $L$. Otherwise, for $N\ge3$,
\[
 |cw|\le T(m)+T(N-m)=T(N)-m(N-m)\le T(N)-2,
\]
since $1\le m\le N-1$. Section~\ref{sec:main} already settled $N=1,2$ on arbitrary graphs.

\paragraph{Running time.}
All path searches use breadth-first search in the transition graph or its reversal. There are at most $N-1$ increases of $j$. A certificate stores one previous rule and a path, or the current prefix with at most $n$ return paths. Each extraction calls at most one previous rule. Word evaluations therefore require only polynomial time. In Lemma~\ref{bridge} each difference is integral with entries of absolute value at most $n$. All minors of order $d\le n$ have absolute value at most $d!\,n^d$, so exact rank tests by fraction-free elimination take polynomial time. This proves Theorem~\ref{thm}.\hspace*{\fill}\nobreak\hspace{.5em}$\square$

\newpage
\section{Consequences and verification}
\paragraph{A rank decrease at a prescribed word.}
Let $w$ have rank $r$, and let $P$ consist of the unique sources of its singleton fibres. If at least one such source is avoidable, Theorem~\ref{thm} supplies a prefix $b$ with
\[
              \rk(bw)<r,\qquad |b|\le L(n-|P|+1)\le L(2(n-r)+1).
\]
Indeed, the output belonging to a missing source is lost, and $Qbw\subseteq Qw$. The last inequality follows by counting sources, since $n\ge |P|+2(r-|P|)$. For instance, at rank $n-2$ the extra length is at most $L(5)=13$ whenever an avoidable singleton source exists. This estimate depends on the rank loss already incurred, even if the automaton has many states.

\paragraph{Limits of the argument.}
The conversion in Lemma~\ref{two} uses a separate test for each missing point. Those tests can give different words. They do not force one word to miss the entire target, and the rank argument need not apply when every fibre has at least two sources.

\paragraph{Formal proof and computation.}
The \href{https://github.com/piggy20060821/automata-rank-and-compression/tree/1aec7e3b318eb690a108e116e86186a58093ad45/avoiding-a-state/code}{\underline{Lean 4 project}} contains the complete length proof. The general statement is \src{Omit146}{Cerny146.avoid}, with the single-state case in \src{Omit146}{Cerny146.one}. The prefix conversion is \src{Convert146}{convert}, the two-step count is \src{Counting146}{race}, and the last intervention is \src{TestBoth146}{short\_bridge}. The algorithm, its bit complexity and the rank consequence above are paper arguments.

An accompanying \href{https://github.com/piggy20060821/automata-rank-and-compression/blob/1aec7e3b318eb690a108e116e86186a58093ad45/avoiding-a-state/checks/triangle.py}{\underline{Python check}} compares the construction with breadth-first search on subsets. For $2\le n\le4$ we enumerated all pairs of letter tables up to interchange, allowing repeated letters, and every nonempty target admitting a solution. All $466\,999$ resulting instances met the bound. Of the $130\,295$ with $N=2$, exactly $5\,123$ had shortest length two. The construction need not give a shortest word.

\paragraph{Version and assistance.}
This revision replaces the length estimate and proof in~\cite{vone}. OpenAI Codex assisted with mathematical exploration, proof development, Lean formalization and computation, and generated most of the manuscript text.

\end{document}